\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=1.12in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\newcommand{\R}{\mathbb R}

\newcommand{\ii}{\mathrm i}
\newcommand{\e}{\mathrm e}

\allowdisplaybreaks[1]
\date{}

\newcommand{\ind}{\mathbf 1}

\DeclareMathOperator{\tr}{tr}

\newcommand{\OO}{\mathcal O}
\newcommand{\PP}{\mathcal P}
\newcommand{\mfr}{\mathfrak p}
\title[Phase recovery on the square torus]{Sharp phase recovery and isospectral sums of flat line bundles on the square torus}
\hypersetup{pdftitle={Sharp phase recovery and isospectral sums of flat line bundles on the square torus},pdfauthor={Rui Hao}}
\author{Rui Hao}
\dedicatory{\upshape This is the seventh paper in the series \emph{Complex Geometry of Integers}.}
\begin{document}
\begin{abstract}
We study the unlabelled spectrum, with multiplicities, of a direct
sum of flat unitary line bundles on the square torus. We identify
each holonomy phase up to the symmetries of the square. For $r\le4$
summands the dual heat coefficients through squared length $2r^2$
determine the phase multiset. Both this cutoff and the uniform
H\"older exponent $1/(4r)$ are sharp. Any nine distinct phase classes
have linearly independent heat traces. We classify all ten-term
relations over the complex numbers. Each is the difference of the
two fibers of a common point under multiplication by $2+\ii$ and
$2-\ii$, up to scale. This classifies all nontrivial isospectral
pairs of five summands. We compute the rank and generators of the
relation space on every rational grid. A comparison of equal lengths
on translated lattices reduces the shortest-relation problem for
arbitrary real phases to rational phases.
\end{abstract}
\maketitle

\section{Introduction and results}\label{sec:intro}
Write $\OO=\Z[\ii]$ and $X=\C/\OO$. A phase $\alpha=a+\ii b\in X$
specifies the two multipliers $\e^{2\pi\ii a}$ and $\e^{2\pi\ii b}$ of
a flat unitary line bundle over the square torus. The eigenvalues of its
positive connection Laplacian, in units of $4\pi^2$, form the multiset
\begin{equation}\label{eq:spectrum}
 \Lambda_\alpha=\bigl\{|v+\alpha|^2:v\in\OO\bigr\}.
\end{equation}
Indeed, the functions $\exp(2\pi\ii((j+a)x+(k+b)y))$, with $j,k\in\Z$,
form a Fourier basis with these boundary conditions. For the shifted
dual lattice formula on general flat tori see Lin, Wan and Zhang
\cite[Theorem~1.1]{lin}.

For a multiset $A$ of $r$ phases we observe the multiset union
$\Lambda_A=\biguplus_{\alpha\in A}\Lambda_\alpha$, including any zero
eigenvalues. The observation loses the label of the summand that
contributed each eigenvalue. Moreover, it is unchanged by applying a
different symmetry of the square to each summand. We therefore represent
each phase by the unique point in
\[
 \mathcal D=\{(a,b):0\le a\le b\le 1/2\}
\]
obtained by independent sign changes, translations by integers and
coordinate interchange. Equivalently the group on $X$ is generated by the
four Gaussian units and complex conjugation. Our inverse problem is to
recover a multiset in $\mathcal D$. A common change of coordinates on
the base torus alone would give a finer equivalence relation.

For $t>0$ and integers $n\ge 0$, put
\begin{align}
 H_\alpha(t)&=\sum_{v\in\OO}\exp(-t|v+\alpha|^2),\nonumber\\
 c_\alpha(n)&=\sum_{\substack{v\in\OO\\|v|^2=n}}
       \exp\bigl(2\pi\ii\operatorname{Re}(\bar v\alpha)\bigr).
 \label{eq:shells}
\end{align}
A subscript $A$ means a sum over $A$ with multiplicity. Poisson summation
gives the dual expansion
\begin{equation}\label{eq:poisson}
 H_A(t)=\frac{\pi}{t}\sum_{n\ge 0}c_A(n)\exp(-\pi^2 n/t),
 \qquad c_A(0)=r .
\end{equation}
The spectrum, the heat trace and the full sequence of dual coefficients
determine one another. In each exponential series one can recover the
least exponent and its coefficient by a limit, subtract its contribution
and repeat. Both series converge absolutely at every positive time.
The same argument identifies linear relations for the three sets of
data. In particular, the cutoff below refers to the \emph{dual} squared
length $n$. The estimate starts with errors in those coefficients.

For two multisets of the same cardinality, listed in $\mathcal D$, let
\[
 d(A,B)=\min_{\sigma\in\mathfrak S_r}
        \max_{1\le j\le r}\|\alpha_j-\beta_{\sigma(j)}\|_\infty .
\]
\begin{theorem}[Recovery threshold and stability]\label{thm:threshold}
Let $1\le r\le4$. Then
\begin{equation}\label{eq:bound}
 d(A,B)\le C_r
 \left(\max_{1\le n\le 2r^2}|c_A(n)-c_B(n)|\right)^{1/(4r)} .
\end{equation}
The integer $2r^2$ is the least uniform cutoff for uniqueness. The exponent
in \eqref{eq:bound} is optimal, even if the maximum includes any additional
fixed finite set of shells. For each $r\ge5$ there are distinct phase
multisets of size $r$ with the same complete spectrum.
\end{theorem}

Two features of the square lattice enter the transition.
Below rank five, symmetric polynomials in two cosine coordinates give
enough moments to reconstruct the phases. At squared length $25$ the
orbits of $(5,0)$ and $(4,3)$ coincide in length. A power sum identity
separates their contributions at rank four. In the opposite direction,
multiplication by $2+\ii$ and by $2-\ii$ produces two different
decompositions of a single scaled spectrum into five spectra.

Our second result concerns arbitrary complex coefficients on a finite
grid. For $N\ge1$ write
\[
 X_N=N^{-1}\OO/\OO,\quad
 A_N=\binom{\lfloor N/2\rfloor+2}{2},\quad
 \PP_N=\{p\text{ prime}:p\mid N,\ p\equiv1\pmod4\}.
\]
There are $A_N$ representatives in $\mathcal D$. Write $D_N$ for the
dimension over $\C$ of the span of the $H_\alpha$ with $\alpha\in X_N$.
For each $p\in\PP_N$ choose a Gaussian prime $\pi_p$ of norm $p$.

\begin{theorem}[Relations on a rational grid]\label{thm:grid}
After square symmetries have been identified, every complex linear
relation among the heat traces on $X_N$ is a linear combination of
\begin{equation}\label{eq:relations}
 \sum_{\pi_p\alpha=\beta} H_\alpha
       =\sum_{\bar\pi_p\alpha=\beta}H_\alpha,
 \qquad p\in\PP_N,\quad \beta\in X_{N/p}.
\end{equation}
Both fibers lie in $X_N$ and are counted before taking symmetry classes.
If $\PP_N$ is empty, $D_N=A_N$. Otherwise, with $e_N=1$ for odd $N$
and $e_N=3/2$ for even $N$,
\begin{equation}\label{eq:dimension}
 D_N=\frac{N^2}{8}\prod_{p\in\PP_N}(1-p^{-2})
      +\frac{e_NN}{2}\prod_{p\in\PP_N}(1+p^{-1}).
\end{equation}
\end{theorem}

At a rational phase $a/N$, rescaling \eqref{eq:spectrum} gives the norm
series of a Gaussian residue class $a\bmod N\OO$. Such series belong to
the setting of binary theta functions with congruence conditions.
Okano \cite[Theorem~2.2]{okano} relates congruence theta functions to
ray class theta functions. We use primes in ray classes to separate
the invertible residue classes. We then determine the contribution of
the remaining classes by comparing two ways of dividing a Gaussian
integer of given norm by a prime above $p$.

The dimension formula does not by itself bound the number of nonzero
terms in a relation. We can also determine the shortest relations,
even for phases outside all rational grids. For a phase $\beta$ let
$\mathcal A_\pm(\beta)$ be the five preimages of $\beta$ under
multiplication by $2\pm\ii$, taken with multiplicity in $\mathcal D$.
Call $\beta$ a mirror point if $\beta=\epsilon\bar\beta$ in $X$ for
some Gaussian unit $\epsilon$.

\begin{theorem}[Shortest linear relations]\label{thm:short}
Any nine or fewer distinct phase classes have linearly independent
heat traces over $\C$. If $1\le s\le10$ distinct classes with coefficients
$c_j\ne0$ satisfy $\sum_{j=1}^s c_j H_{\alpha_j}=0$, then $s=10$.
For some non-mirror point $\beta$ their classes and coefficients,
up to a common nonzero factor, are exactly those in
\begin{equation}\label{eq:short}
 \sum_{\alpha\in\mathcal A_+(\beta)} H_\alpha
       -\sum_{\alpha\in\mathcal A_-(\beta)} H_\alpha=0 .
\end{equation}
Conversely, every such $\beta$ gives a relation on ten distinct classes.
\end{theorem}

Thus every nontrivial isospectral pair of five summands is a pair of
conjugate norm-five fibers. Indeed, after cancellations the multiplicity
difference must still have ten nonzero entries, so neither repetitions
nor cancellations occur. More generally, two different weighted sums
with at most four distinct classes each cannot have identical full
spectral data, even for complex weights. The finite cutoff and stability
estimate in Theorem~\ref{thm:threshold} concern equal weights.

The same classification holds for the regularized resolvent traces
\[
 R_\alpha(s)=\sum_{\lambda\in\Lambda_\alpha}
       \left(\frac1{\lambda+s}-\frac1{\lambda+1}\right).
\]
The series converges normally away from its poles by the fourth-power
decay in the lattice index. Residues recover the multiplicities and
the chosen subtraction makes every spectral relation an identity of
the functions $R_\alpha$.

Sections~\ref{sec:recovery} and \ref{sec:stability} prove
Theorem~\ref{thm:threshold} for unrestricted real phases.
Sections~\ref{sec:local} and \ref{sec:rank} prove Theorem~\ref{thm:grid}.
Section~\ref{sec:first} identifies the first exceptional grid.
Sections~\ref{sec:rect} and \ref{sec:rationalshort} classify the
shortest rational relations by counting lifts of unit residues.
Section~\ref{sec:irr} reduces the general case to the rational one
using individual spectral multiplicities.

\section{Finite reconstruction and the first isospectral pair}\label{sec:recovery}
\subsection{Two coordinates for a phase}
For $\alpha=(a,b)$ put
\[
 x=\cos(2\pi a),\qquad y=\cos(2\pi b),\qquad
 S=x+y,\quad T=xy,\quad Z=S+\ii T.
\]
The complex number $Z$ determines $\alpha$ in $\mathcal D$. The roots
of $u^2-Su+T$ give the cosine coordinates, and $\cos(2\pi a)$ is
strictly decreasing on $[0,1/2]$. We will reconstruct the power sums
of $Z$ from the mixed moments
\[
 M_{jk}=\sum_{\alpha\in A}S_\alpha^jT_\alpha^k,\qquad M_{00}=r.
\]

Let $C_j(\cos t)=\cos(jt)$ denote the Chebyshev polynomial of the
first kind. For $h\ge k\ge0$ and $h>0$ the signed permutations of
$(h,k)$ contribute to $c_\alpha(h^2+k^2)$ the polynomial
\begin{equation}\label{eq:orbit}
 Q_{hk}=m_{hk}\big(C_h(x)C_k(y)+C_h(y)C_k(x)\big),\qquad
 m_{hk}=\begin{cases}2& k=0\ \text{or}\ h=k,\\4&0<k<h.\end{cases}
\end{equation}
Summing the characters over the two signs of a nonzero coordinate
gives the cosine factors. The cases $h=k$ and $k=0$ account for the
smaller orbit size.

\begin{lemma}\label{lem:triangle}
Order monomials $S^jT^k$ by $(j+k,k)$ lexicographically. The last
monomial in $Q_{hk}$ is a nonzero multiple of $S^{h-k}T^k$.
\end{lemma}
\begin{proof}
For $u\ge v$ one has $x^uy^v+x^vy^u=T^vP_{u-v}$, with
$P_0=2$, $P_1=S$ and $P_{j+2}=SP_{j+1}-TP_j$.
For $j\ge1$ the leading term of $P_j$ is $S^j$ and all other terms
have smaller total degree in $(S,T)$. Thus a symmetrized pair of
exponents contributes total degree at most their maximum. In
\eqref{eq:orbit} that maximum is $h$. A lower term of a Chebyshev
polynomial can keep degree $h$ only by decreasing the smaller exponent.
The leading coefficients of both Chebyshev polynomials are positive.
\end{proof}

\subsection{The exceptional shell}
The following table gives the shells needed at successive degrees.
A monomial in the last column stands for its sum over the phases.
\begin{center}
\begin{tabular}{@{}cll@{}}
\toprule
Degree & Squared lengths & Moments obtained in order\\
\midrule
1 & $1,2$ & $S,T$\\
2 & $4,5,8$ & $S^2,ST,T^2$\\
3 & $9,10,13,18$ & $S^3,S^2T,ST^2,T^3$\\
4 & $16,17,20$ & $S^4,S^3T,S^2T^2$\\
4 & $25,32$ & $ST^3,T^4$\\
\bottomrule
\end{tabular}
\end{center}
Every listed length other than $25$ has a single orbit, as one sees
by checking the squares through $5^2$. The two representations
$25=5^2+0^2=4^2+3^2$ give
\begin{align}
 c_\alpha(25)&=Q_{50}+Q_{43}\nonumber\\
 &=32S^5-256S^3T-24S^3+128ST^3
       +320ST^2+168ST-2S .\label{eq:25}
\end{align}
At rank four the first four power sums of the four $S$'s have already
been obtained. Newton's identities give the monic quartic with these
roots. Multiplying its equation by $S$ and summing gives $M_{50}$.
We can therefore solve \eqref{eq:25} for $M_{13}$ after summation.
Lemma~\ref{lem:triangle} now gives $M_{04}$ from shell $32$.
In particular, fourteen specified real numbers suffice at rank four.
The minimality assertion concerns the largest shell index.

For each $r\le4$, stop at degree $r$ and form
\begin{equation}\label{eq:powers}
 p_j=\sum_{k=0}^j\binom jk\ii^k M_{j-k,k}
     =\sum_{\alpha\in A}Z_\alpha^j,\qquad 1\le j\le r .
\end{equation}
Starting with $b_0=1$, the recursion
$m b_m=-\sum_{j=1}^m b_{m-j}p_j$ gives
\[
 z^r+b_1 z^{r-1}+\cdots+b_r
    =\prod_{\alpha\in A}(z-Z_\alpha).
\]
Each root yields one unordered cosine pair. This argument allows
coincidences both among the $S$'s and among the phases themselves.

\subsection{A lower bound for the cutoff}
For $\phi=0$ and $\phi=1/(4r)$ form the two multisets
\[
 A_\phi=\{(u_j,1/2-u_j):0\le j<r\},
 \qquad u_j=\phi+j/(2r).
\]
Here $S=0$ and $T=-\cos^2(2\pi u_j)$. If $h^2+k^2<2r^2$, then
$h+k<2r$. At $y=-x$ the symmetric polynomial $Q_{hk}$ is even in
$x$ and has degree at most $h+k$. It is a polynomial in $T$ of
degree less than $r$. The sums of these powers of $T$ are independent
of $\phi$, since in $\cos^{2m}(2\pi u_j)$ all nonconstant frequencies
are of the form $2\ell$ with $0<|\ell|\le m<r$ and cancel on summing
over $j$. At length $2r^2$ only $h=k=r$ reaches $h+k=2r$.
Its contribution is $4(-1)^r\cos^2(2\pi r u_j)$, so the difference
of the two shell sums is $4r(-1)^r$.

\subsection{Coverings and disjoint isospectral multisets}
For $0\ne\gamma\in\OO$, multiplication by $\gamma$ on $X$ has
degree $d=|\gamma|^2$. The shifted lattices in a fiber over $\beta$
partition $\gamma^{-1}(\OO+\beta)$. Consequently
\begin{equation}\label{eq:fiber}
 \sum_{\gamma\alpha=\beta} H_\alpha(t)=H_\beta(t/d).
\end{equation}
This proves the identities \eqref{eq:relations}. For
$\gamma=2+\ii$ and $2-\ii$ take $\beta=(1+2\ii)/5$. Solving
the two congruences modulo $25$ and folding into $\mathcal D$ gives
\begin{equation}\label{eq:example}
\begin{array}{c|ccccc}
 \gamma &\multicolumn{5}{c}{\text{coordinates multiplied by }25}\\ \hline
 2+\ii &(1,7)&(2,11)&(3,4)&(6,8)&(9,12)\\
 2-\ii &(0,5)&(0,10)&(5,5)&(5,10)&(10,10)
\end{array}
\end{equation}
Figure~\ref{fig:example} displays the two sets and their first spectral lines.
All ten classes are distinct. Adding the same multiset to both sides
gives failure of uniqueness at every larger rank.

\begin{figure}[tbp]
\centering
\setlength{\unitlength}{1pt}
\begin{picture}(385,154)
\put(15,12){\line(0,1){125}}\put(15,137){\line(1,0){125}}
\put(15,12){\line(1,1){125}}
\multiput(15,42)(0,30){4}{\line(-1,0){3}}
\multiput(45,137)(30,0){4}{\line(0,1){3}}
\put(9,12){\makebox(0,0)[r]{\scriptsize 0}}
\put(9,72){\makebox(0,0)[r]{\scriptsize 6}}
\put(9,132){\makebox(0,0)[r]{\scriptsize 12}}
\put(15,146){\makebox(0,0){\scriptsize 0}}
\put(75,146){\makebox(0,0){\scriptsize 6}}
\put(135,146){\makebox(0,0){\scriptsize 12}}
\put(25,82){\circle*{5}}\put(35,122){\circle*{5}}
\put(45,52){\circle*{5}}\put(75,92){\circle*{5}}\put(105,132){\circle*{5}}
\put(12,59){\framebox(6,6){}}\put(12,109){\framebox(6,6){}}
\put(62,59){\framebox(6,6){}}\put(62,109){\framebox(6,6){}}
\put(112,109){\framebox(6,6){}}
\put(171,133){\circle*{5}}\put(183,130){\small Fiber of $2+\ii$}
\put(168,110){\framebox(6,6){}}\put(183,110){\small Fiber of $2-\ii$}
\put(165,84){\small Common spectrum, in units of $1/625$}
\put(166,36){\line(1,0){210}}
\multiput(166,36)(40,0){6}{\line(0,-1){3}}
\put(166,24){\makebox(0,0){\scriptsize 0}}
\put(206,24){\makebox(0,0){\scriptsize 100}}
\put(246,24){\makebox(0,0){\scriptsize 200}}
\put(286,24){\makebox(0,0){\scriptsize 300}}
\put(326,24){\makebox(0,0){\scriptsize 400}}
\put(366,24){\makebox(0,0){\scriptsize 500}}
\linethickness{1pt}
\put(176,36){\line(0,1){17}}
\put(186,36){\line(0,1){17}}
\put(206,36){\line(0,1){17}}
\put(216,36){\line(0,1){17}}
\put(246,36){\line(0,1){17}}
\put(256,36){\line(0,1){17}}
\put(266,36){\line(0,1){17}}
\put(296,36){\line(0,1){34}}
\put(326,36){\line(0,1){17}}
\put(336,36){\line(0,1){34}}
\put(346,36){\line(0,1){17}}
\put(366,36){\line(0,1){17}}
\end{picture}
\caption{On the left, the two fibers in \eqref{eq:example} in the
triangle $0\le25a\le25b\le12.5$, with $25a$ horizontal.
On the right, the first twelve distinct eigenvalues of either sum.
The heights give multiplicities, with double eigenvalues at $325/625$
and $425/625$.}\label{fig:example}
\end{figure}

The disjointness in this example holds for a continuous family.
\begin{proposition}\label{prop:mirror}
The fibers over a mirror point under $2+\ii$ and $2-\ii$ agree after
square symmetries. Over any other point the two fibers represent ten
distinct symmetry classes.
\end{proposition}
\begin{proof}
At a mirror point the map $\alpha\mapsto\epsilon\bar\alpha$ pairs
the fibers. Suppose now that $\beta$ is off the mirrors, and write
$\pi=2+\ii$. Within a single fiber two distinct points cannot be unit
multiples, since a nonidentity unit fixing $\beta$ forces $2\beta=0$,
hence $\bar\beta=\beta$. If $\alpha'=\epsilon\bar\alpha$ belongs to
the same fiber as $\alpha$, their difference is killed by both $\pi$
and $\bar\pi$ (conjugate the difference and use $\bar\epsilon=\epsilon^{-1}$).
Coprimality gives $\alpha'=\alpha$.

Across fibers a conjugation followed by a unit would put $\beta$ on
a mirror. For each unit $\epsilon$ there is at most one solution to
$\pi\alpha=\beta$, $\bar\pi\epsilon\alpha=\beta$, again by coprimality.
Thus at most four classes can be common. If there were even one,
cancelling all common classes would leave a nonempty isospectral pair
of size at most four, contrary to the reconstruction just proved.
\end{proof}

\section{Stability and its sharpness}\label{sec:stability}
We record the root estimate used twice in the reconstruction. For
related quantitative bounds see Beauzamy \cite{beau}.
\begin{lemma}\label{lem:roots}
Let two monic polynomials of degree $m$ have all roots in a fixed
disc. If the maximum coefficient difference is $\epsilon$, the roots
can be paired, with multiplicity, at distance at most $C\epsilon^{1/m}$,
where $C$ depends only on $m$ and the disc.
\end{lemma}
\begin{proof}
It suffices to treat small positive $\epsilon$. Take discs of radius
$L\epsilon^{1/m}$ around the first set of roots. On the boundary of
their union the first polynomial has modulus at least $L^m\epsilon$,
whereas the difference of the polynomials is bounded by $C_0\epsilon$
on the original disc enlarged by one. Choose $L^m>C_0$. Rouch\'e's
theorem gives the same number of roots in each component of the union
for both polynomials. A small enlargement avoids tangencies. Each
component has diameter at most $2m$ times the enlarged radius.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:threshold}]
Let $\delta$ denote the maximum in \eqref{eq:bound}. Every step up
to the coefficients $b_j$ is polynomial in the shell data, including
the computation of $M_{50}$ in \eqref{eq:25}. On the compact set of
admissible data the coefficient error is thus $O_r(\delta)$.
Lemma~\ref{lem:roots} pairs the $Z$'s to within $O_r(\delta^{1/r})$.
Applying it to $u^2-Su+T$ gives paired cosines to within
$O_r(\delta^{1/(2r)})$. Sorting two real pairs preserves this bound.
The inverse cosine is uniformly $1/2$-H\"older on $[-1,1]$, proving
\eqref{eq:bound}. On compact sets where the $Z$'s are separated,
the two cosine coordinates of each point are separated, and all
cosines stay away from $\pm1$, the same argument with simple roots
gives a Lipschitz estimate.

For the lower bound take the root multisets of
$P(u)=\prod_{j=1}^r(u-j)$ and $P(u)+1/100$. Each has one real root
in every $(j-1/4,j+1/4)$, since $P$ changes sign there and its
endpoint moduli are at least $(1/4)(3/4)^{r-1}>1/100$.
The power sums agree through order $r-1$ and differ by $r/100$
in absolute value at order $r$. For every such root $u$ prescribe
the cosines
\[
 x=1-\eta^2(3+\sqrt u),\qquad y=1-\eta^2(3-\sqrt u),
 \qquad 0<\eta\ll1 .
\]
These are admissible, with $S=2-6\eta^2$ and
$T=(1-3\eta^2)^2-\eta^4u$. Dividing the resulting phase coordinates
by $\eta$ gives two distinct limiting multisets, by
$\arccos(1-v)\sim\sqrt{2v}$. Hence their distance is $\asymp\eta$.
On each fixed shell the coefficient is a polynomial in $S,T$.
After the substitution, the coefficient of $u^j$ is $O(\eta^{4j})$.
The power sum cancellations therefore give differences $O(\eta^{4r})$
on every fixed finite collection of shells. At $2r^2$ the coefficient
of $T^r$ is $4^r$ from $Q_{rr}$, and all other terms have smaller
$T$-degree since $h+k<2r$ on the remaining orbits. The absolute
difference there is exactly $4^rr\eta^{4r}/100$. This proves optimality.
\end{proof}

\section{The span of norm shells on a rational grid}\label{sec:local}
We work with the original eigenvalues on $X_N$. The integer $n$
in this section labels the eigenvalue $n/N^2$.

\subsection{Two division maps and their difference}
Set $V_N=\C[\OO/N\OO]$ with basis $[v]$ indexed by residue classes.
Write $T_a[v]=[av]$ and $J[v]=[\bar v]$. Let $W_N$ be the fixed
space of the unit group $\mu_4=\{1,-1,\ii,-\ii\}$ and use a superscript
$+$ for the fixed space of $J$. In $W_N^+$ put
\[
 w_n^{(N)}=\sum_{\substack{v\in\OO\\|v|^2=n}}[v],\qquad n\ge0.
\]
The coordinate at $[a]$ is the multiplicity of $n/N^2$ in
$\Lambda_{a/N}$. Hence $D_N$ is the dimension of the span of these
vectors. We usually suppress the superscript.

For $p\in\PP_N$ abbreviate $\pi_p$ by $\pi$ and set
\begin{equation}\label{eq:phi}
 \Phi_p:V_N\longrightarrow V_{N/p},\qquad
 [v]\longmapsto \ind_{\pi\mid v}[v/\pi]
              -\ind_{\bar\pi\mid v}[v/\bar\pi].
\end{equation}
Terms with a false divisibility condition are omitted. This map is
well defined because $N/\pi=\bar\pi(N/p)$ and likewise for $\bar\pi$.
It preserves the unit invariants and satisfies $\Phi_p J=-J\Phi_p$.
Both terms give $w_{n/p}^{(N/p)}$ on $w_n$ if $p\mid n$ and zero
otherwise. This includes $n=0$. For $S\subseteq\PP_N$ define
\[
 K(N,S)=W_N\cap\bigcap_{p\in S}\ker\Phi_p .
\]
We shall show that
\begin{equation}\label{eq:target}
 \operatorname{span}_{\C}\{w_n:n>0\}=K(N,\PP_N)^+.
\end{equation}
The inclusion from left to right has just been established. In
particular, equality will also put $w_0$ in the span.

\subsection{Invertible residues}
Let $U_N=(\OO/N\OO)^\times$. The $w_n$ with $(n,N)=1$ span the
part of $W_N^+$ supported on $U_N$. Indeed, each invertible residue
class $u$ contains a Gaussian prime of odd rational prime norm. To
see this, apply the ray class field theorem and Chebotarev's theorem
to the ray class of the principal ideal $(u)$, using a lift of $u$
and modulus $N\OO$ \cite[Theorem~3.23 and the discussion of ray
class fields]{milne}. This class has positive prime ideal density.
Prime ideals of residue degree two have convergent reciprocal norm
sum, so we may choose a prime ideal of degree one away from $2N$.
The ray class condition gives a generator congruent to $u$.
All elements of its norm are the unit multiples of this generator
and of its conjugate. Their shell is therefore a nonzero multiple
of the orbit sum of $u$. For $N=1$ the assertion follows from $w_1$.

\subsection{Character spaces and valuation coordinates}
The action of $U_N$ decomposes $W_N$ into character spaces indexed by
characters $\chi$ trivial on the image of $\mu_4$. The projection of
$[1]$ to the $\chi$-space is
\[
 e_\chi=\frac{1}{|U_N|}\sum_{u\in U_N}\chi(u)^{-1}[u].
\]
Conjugation takes $e_\chi$ to $e_{\chi^J}$, where
$\chi^J(u)=\chi(\bar u)$. The preceding argument supplies
$e_\chi+e_{\chi^J}$ from the coprime shells, including $2e_\chi$
when $\chi=\chi^J$.

For each $\mfr\mid N\OO$ choose a generator $\rho_\mfr$ and use
conjugate choices at split primes. Let $E_\mfr$ be the exponent in
$N\OO$, let $c_\mfr$ be the conductor exponent of the local character
(zero for the trivial one), and put $a_\mfr=E_\mfr-c_\mfr$. Then
the $\chi$-space has basis
\begin{equation}\label{eq:valbasis}
 \left(\prod_{\mfr\mid N\OO}T_{\rho_\mfr}^{j_\mfr}\right)e_\chi,
 \qquad 0\le j_\mfr\le a_\mfr.
\end{equation}
Indeed, the $U_N$-orbits consist of classes with prescribed truncated
valuations. At valuation $j$ the local stabilizer consists of the units
congruent to $1$ modulo $\mfr^{E_\mfr-j}$, with the full group at
$j=E_\mfr$. A character occurs once on this orbit precisely when it
is trivial on the stabilizer, giving the stated bounds. The nonzero
projections have disjoint supports.

In this basis $x=T_{\rho_\mfr}$ raises its own index by one until
the last level. At that level it acts by a scalar. If $c_\mfr>0$
the next orbit does not support the character and the scalar is zero.
If $c_\mfr=0$ the local residue is already zero and $x$ acts like
a unit equal to $1$ there and to $\rho_\mfr$ at every other factor.
In particular an exponent above its bound can only decrease the
total degree of a monomial upon reduction. This describes the
character space as a tensor product of the local coordinate spaces.

\subsection{The local kernel at a split prime}
Fix $p=\pi\bar\pi$ and denote its two operators by $x,y$, with
bounds $a,b$ in \eqref{eq:valbasis}. Group the two factors together.
Define
\[
 h_j(x,y)=\sum_{u+v=j,\ u,v\ge0}x^uy^v\qquad (j\ge0).
\]
The local kernel of \eqref{eq:phi} on this character space is the span
of $h_j$ applied to the initial vector, $0\le j\le a+b$.

To verify the assertion, note first that $\Phi_p$ intertwines the
unit actions via reduction $U_N\to U_{N/p}$. This reduction is onto
by the Chinese remainder theorem. The character descends exactly
when $a,b\ge1$. Otherwise the map vanishes on the character space.
When it descends, the target has bounds $a-1,b-1$ (a removed factor
has a single level). Reduction sends $e_\chi$ to the normalized
vector $e'_\chi$ of the descended character. On monomials one has
\begin{align}
 \Phi_p(x^i y^j e_\chi)
 &=\ind_{i>0}(x')^{i-1}(y')^j e'_\chi
   -\ind_{j>0}(x')^i(y')^{j-1}e'_\chi . \label{eq:localmap}
\end{align}
This follows by dividing the representatives $\pi^i\bar\pi^j u$.
The formula holds also for unreduced exponents. Operators at other
primes commute with the division maps, with their moduli reduced on
the target side. Thus the other indices in \eqref{eq:valbasis}
are unchanged.

For $1\le i\le a$ and $0\le j<b$, the first terms of
\eqref{eq:localmap} give every target basis vector once. The second
terms have strictly lower $y'$-index, even if an $x'$-power must be
reduced. The resulting triangular matrix gives surjectivity.
In both the descending and the vanishing cases the local kernel
dimension is $(a+1)(b+1)-ab=a+b+1$.

The two sums obtained by applying \eqref{eq:localmap} to $h_j$
cancel. For $0\le j\le a+b$, the part of highest total degree after
reduction is the nonempty sum of the monomials with $u+v=j$,
$u\le a$ and $v\le b$. All other terms have lower degree.
These $a+b+1$ vectors are independent, proving the assertion.

\subsection{Completing the span argument}
In each character space, taking the intersection of these kernels
amounts to taking the tensor product of the corresponding local
kernels with the unrestricted factors at the other primes. This follows
by extending a basis of each local kernel to a basis of its factor.
At an inert prime $p\mid N$ use $T_p^j$, and at $2\mid N$ use
$T_{1+\ii}^j$. Unique factorization in $\OO$ gives for each coprime
shell $w_m$ the operations in the table below independently at each prime.
\[
 \begin{array}{c|c|c}
 \text{prime type}&\text{operator}&\text{new index}\\ \hline
 \text{split}& h_j(T_\pi,T_{\bar\pi})&mp^j\\
 \text{inert}& T_p^j& mp^{2j}\\
 \text{ramified}&T_{1+\ii}^j&m2^j .
 \end{array}
\]
The four units have already been counted in $w_m$. Each operator
commutes with $J$ on $W_N$, since $1-\ii$ and $1+\ii$ are associates.

For a pair $\chi\ne\chi^J$, projection to the first character space
identifies the $J$-fixed part of the pair with that first space.
Applying the displayed operators to $e_\chi+e_{\chi^J}$ therefore
spans the fixed part of the joint kernel on the pair. For a
self-conjugate character all the displayed generators from $e_\chi$
are already fixed by $J$. This proves \eqref{eq:target} without
assuming that the projection of an individual shell to one character
is itself a linear combination of shells.

Finally, the annihilator of an intersection of kernels in a
finite-dimensional space is the sum of the transpose images.
The conditions defining $W_N^+$ give the symmetry differences.
In the coordinate $[b]$ of the target in \eqref{eq:phi}, the first
term sums the source coordinates with
$v\equiv\pi b\bmod \pi(N/p)\OO$. For $\alpha=v/N$ this says
$\bar\pi\alpha=b/(N/p)$ in $X$. The other term interchanges $\pi$
and $\bar\pi$. Thus the transposes give precisely the relations
\eqref{eq:relations} up to sign, proving the generation statement.

\section{Counting the independent heat traces}\label{sec:rank}
For $p\in\PP_N\setminus S$ there is an exact sequence
\begin{equation}\label{eq:exact}
 0\longrightarrow K(N,S\cup\{p\})\longrightarrow K(N,S)
   \xrightarrow{\ \Phi_p\ }K(N/p,S)\longrightarrow0 .
\end{equation}
Indeed, for each character in the target take its lift to $U_N$.
The local kernel conditions at primes of $S$ are unchanged under the
identification by valuation indices. To see this directly, division
at $p$ commutes with division at each of those primes, and
\eqref{eq:localmap} is the identity on their indices. The terminal
scalars for operators away from $p$ are unchanged because the
character is lifted by reduction. The triangular preimages above
therefore give surjectivity with these conditions imposed.

Since $\Phi_p$ anticommutes with $J$, the involution on the quotient
in \eqref{eq:exact} corresponds to $-J$ on the target. Thus imposing
one kernel condition subtracts the target dimension and adds its
$J$-trace. Write
\[
 B(M)=\dim W_M,\qquad E(M)=\tr(J|W_M)=2A_M-B(M).
\]
By counting fixed points of the four units, with $g=\gcd(2,M)$,
\[
 B(M)=\tfrac14(M^2+g^2+2g),\qquad E(M)=e_M M.
\]
In fact $-1$ fixes $g^2$ classes and each of $\pm\ii$ fixes $g$.
Iterating \eqref{eq:exact}, with $P=\prod_{p\in\PP_N}p$, gives
\[
 2D_N=\sum_{d\mid P}\bigl(\mu(d)B(N/d)+E(N/d)\bigr),
\]
where $\mu$ is the M\"obius function. For $P=1$ this is $2A_N$.
Otherwise all divisors of $P$ are odd, the constant terms involving
$g$ cancel, and the two remaining divisor sums factor to give
\eqref{eq:dimension}. This completes the proof of
Theorem~\ref{thm:grid}.

\section{The first exceptional denominator}\label{sec:first}
\begin{corollary}\label{cor:first}
For $N<25$ all distinct phase classes on $X_N$ have linearly independent
heat traces. On $X_{25}$ the unique relation up to scale is the
difference of the two rows of \eqref{eq:example}. In particular,
every nonidentical isospectral pair of size five on this grid is
that pair up to interchange and the stated symmetries.
\end{corollary}
\begin{proof}
For $N<25$ and $p\in\PP_N$ one has $N/p\le4$. Every point in $X_M$
for $M\le4$ lies on a mirror, since the two folded coordinates either
coincide or one is $0$ or $1/2$. The argument for mirror points in
Proposition~\ref{prop:mirror} applies to every conjugate pair of
coverings. Thus all generators are trivial. At $N=25$ formula
\eqref{eq:dimension} gives $D_{25}=90$, while $A_{25}=91$.
The nonzero relation in \eqref{eq:example} spans the kernel.
A difference of two multiplicity vectors of mass five can only be
this vector or its negative if nonzero, since each sign occupies five
coordinates of absolute value one in the generator.
\end{proof}

\begin{center}
\begin{minipage}{.98\linewidth}\centering
\smallskip\noindent\textsc{Dimensions and relation counts for selected grids}\par\smallskip
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
$N$&24&25&30&65&100&125\\
\midrule
$A_N$&91&91&136&561&1326&2016\\
$D_N$&91&90&135&546&1290&1950\\
$A_N-D_N$&0&1&1&15&36&66\\
\bottomrule
\end{tabular}
\end{minipage}
\end{center}

\subsection*{Finite verification}
The accompanying script \texttt{check\_torus.py} expands
\eqref{eq:25}, enumerates the two fibers in \eqref{eq:example}
and checks the rank at $N=25$ independently of the dimension formula.
For $1\le n\le625$ it counts lattice points of norm $n$ by folded
residue class modulo $25$, then divides each count by the orbit
size to recover the multiplicity for one representative. The matrix
has rank $90$ modulo $1\,000\,003$, certifying the same lower bound
in characteristic zero. Identity \eqref{eq:fiber} supplies the
upper bound for all shells. For $1\le n<625$ the column of the
origin vanishes as well. This observation uses positive physical
norms only, a separate truncation from \eqref{eq:bound}.

\section{A counting lemma for two residue coordinates}\label{sec:rect}
The proof of Theorem~\ref{thm:short} uses a local fact about partitions.
At a split prime above $5$ a unit residue has four choices for its
first digit and five for every subsequent digit. The two primes above
$5$ give two independent strings of such digits. We first work with
these strings alone.

Fix $e\ge1$ and let $x,y$ be independent strings of length $e$.
A rectangle of depth $(a,b)$ fixes the first $a$ digits of $x$ and
the first $b$ digits of $y$. Length zero means no restriction.
At total depth $e$, call $(a,e-a)$ level $a$. Write $d_1=4$ and
$d_j=5$ for $j\ge2$.

Let a finite group $H$ act coordinatewise, preserving prefixes and
acting freely on the first digit of each coordinate. Write $[P]$ for
the formal symbol of the $H$-orbit of a rectangle $P$, with evaluation
\[
 [P]\longmapsto \sum_{h\in H}\ind_{hP}.
\]
Symbols at a fixed level have disjoint supports after evaluation.
If $P$ has total depth $e-1$, let $\mathcal X(P)$ and $\mathcal Y(P)$
be its children obtained by specifying one more digit of $x$ and $y$,
respectively. Put
\begin{equation}\label{eq:splitrect}
 D(P)=\sum_{Q\in\mathcal X(P)}[Q]-\sum_{Q\in\mathcal Y(P)}[Q].
\end{equation}
Its evaluation is zero. We allow two conventions for counting terms.

\begin{itemize}
\item In the first convention $H$ is trivial. A term is one symbol.
\item In the second convention an involution $\sigma$ exchanges the
two strings by prefix-preserving bijections and normalizes $H$.
A term is $[Q]+[\sigma Q]$, indexed by an unordered orbit under
$\sigma$ on the symbols. A fixed symbol contributes $2[Q]$.
\end{itemize}
Distinct terms have disjoint supports in the \emph{formal} basis.
Their evaluated functions at different levels can overlap.

\begin{lemma}\label{lem:rect}
A nonzero formal combination of at most ten distinct terms at total
depth $e$ that evaluates to zero is a nonzero scalar multiple of
$D(P)$ in the first convention and of $(1+\sigma)D(P)$ in the second.
\end{lemma}
\begin{proof}
Let $A$ and $B$ be the highest and lowest levels with nonzero
coefficients. Necessarily $A>B$, by disjointness at one level.
Fix the first $A-1$ digits of $x$ and $e-A$ digits of $y$.
Only level $A$ can see the next digit of $x$. Comparing all choices
of that digit shows that all the $x$-children of this parent have
the same coefficient, zero included. Whenever the parent has positive
depth, its stabilizer is trivial by first-digit freeness. The children
then represent $d_A$ different symbols. The same assertion holds at
level $B$ with $y$ in place of $x$.

\smallskip\noindent\emph{One symbol per term.}
If $A-B\ge2$, the two extreme levels need at least five children each,
leaving only one parent at each end and no intermediate terms.
The two parents have different depths in $x$, so their indicators
cannot be proportional. If $A-B=1$, each end needs at least four
children per parent. With at most ten terms there is exactly one parent
on each side. They have equal depths and must coincide, with opposite
coefficients. This is \eqref{eq:splitrect}.

\smallskip\noindent\emph{Paired terms.}
Here $B=e-A$. If $e=1$, the evaluation has the form $F(x)+F'(y)$,
where $F'$ is a permutation of $F$. The two functions would be
opposite constants and hence both zero. This is impossible by
disjointness within each level. Thus $e\ge2$, $A\ge2$, and each
highest-level parent orbit uses five different terms. There are at
most two such orbits. Put $g=A-B$.

If $g=1$, the highest children, after merging, give a combination
$G$ of parent indicators of depth $(B,B)$. The relation reads
$G+\sigma G=0$. Nonzero coefficients require two different parent
orbits, exchanged by $\sigma$ and carrying opposite coefficients.
Expanding the children gives $(1+\sigma)D(P)$ up to scale.

Suppose $g\ge2$ and there are two highest parent orbits. They use
all ten terms. After merging, $G$ has depth $(A-1,B)$ and satisfies
$G=-\sigma G$, so it depends only on the first $B$ digits of each
coordinate. If $B=0$ it must be a zero constant. Otherwise, on a
nonzero $(B,B)$ rectangle, the two orbits must cover all
$5^{A-1-B}\ge5$ continuations of the $x$ prefix. Each orbit covers
at most one, since the first digit fixes the group element. This
also gives a contradiction.

It remains to treat one highest parent orbit, represented by
$P$ of depth $(A-1,B)$. Normalize the coefficient of each of its
five $x$-children to one. Subtract $(1+\sigma)D(P)$ formally.
This removes the two extreme levels and inserts the $d=d_{B+1}$
children obtained by extending $y$, together with their reflections.
The original intermediate levels used at most five terms. If $g=2$
the remainder occupies a single level. Its formal coefficients
must all vanish, including those of reflection-fixed symbols counted twice.

If $g\ge3$, the inserted children are at level $A-1>e/2$.
Their parents in the $x$ direction have depths $(A-2,B+1)$ and
belong to $d$ different $H$-orbits. Indeed $A-2\ge1$, so the common
first digit of $x$ fixes the relative group element, while the last
specified digits of $y$ differ. Suppose $q$ of the inserted symbols
have nonzero coefficients after combination with the old terms.
For each of these $q$ symbols the highest-level argument requires
four more siblings from the old intermediate terms. Each of the
other $d-q$ symbols costs at least one old term to cancel.
A paired term contributes at most once above $e/2$. Consequently
\[
 4q+(d-q)=d+3q\le5 .
\]
As $d\ge4$, this forces $q=0$. Their reflections cancel as well.
At most one old term remains and a single term cannot evaluate to
zero. This proves the lemma over $\C$.
\end{proof}

\section{Shortest relations among rational phases}\label{sec:rationalshort}
Consider a relation $\sum_{j=1}^s c_j H_{\alpha_j}=0$ with $s\le10$,
all $c_j\ne0$, on distinct classes of $X_N$. We will identify at
least eight coefficients with those of a single covering relation.
The following observation will then determine the rest.

\begin{lemma}\label{lem:four}
Any four or fewer distinct classes in $X$ have linearly independent
heat traces over $\C$.
\end{lemma}
\begin{proof}
A relation annihilates the constant shell and all shells through
degree three in the table of Section~\ref{sec:recovery}.
Lemma~\ref{lem:triangle} and \eqref{eq:powers} give
$\sum_j c_j Z_{\alpha_j}^k=0$ for $0\le k\le3$. The complex numbers
$Z_{\alpha_j}$ are distinct, so the Vandermonde matrix has full
column rank.
\end{proof}

\subsection{Selecting the largest denominator norm}
Write each phase as $a/\delta\bmod\OO$ with $a,\delta\in\OO$ coprime.
The denominator ideal is the annihilator of the phase and divides
$N\OO$. Put $J=\max_j|\delta_j|^2$. For any invertible residue
$v\bmod N\OO$, choose a Gaussian prime in that class of odd rational
prime norm $\ell$ coprime to $N$, as in Section~\ref{sec:local}.
At the spectral value $\ell/J$ a phase of denominator norm $J'$ can
contribute only if $\ell J'/J$ is integral. Since $J\mid N^2$ and
$J'\le J$, we must have $J'=J$.

For each denominator ideal choose a generator $\delta$. An oriented
symbol specifies that ideal and a unit residue $a\bmod\delta$ up to
multiplication by $\mu_4$. Its value at $v$ is
\[
 f_{\delta,a}(v)=\sum_{\epsilon\in\mu_4}
             \ind_{v\equiv\epsilon a\bmod\delta}.
\]
The eight lattice points of norm $\ell$ give the multiplicity of
$\ell/J$ for $a/\delta$ as
\begin{equation}\label{eq:primemult}
 f_{\delta,a}(v)+f_{\bar\delta,\bar a}(v).
\end{equation}
Changing the generator adjusts the numerator by a unit and leaves
the symbol unchanged. The two symbols may coincide. In that case
we retain both copies. Distinct square classes have disjoint pairs
of formal symbols, because a symbol recovers the phase up to a unit.
The relation therefore gives a nonzero formal combination on the
largest norm whose evaluation vanishes for every invertible $v$.

\subsection{Separating split primes larger than five}
For a split prime $p$ with $p^e\Vert J$ write $\pi\bar\pi=p$ and denote the
exponents of $\pi,\bar\pi$ in $\delta$ by $a,e-a$. By the Chinese
remainder theorem their unit coordinates are independent. A condition
modulo $\pi^a$ fixes $a$ digits of the first coordinate, and likewise
for $\bar\pi^{e-a}$ on the second. The first digit has $p-1$ choices,
each further digit $p$. We may work at the precision present in
$N\OO$, or increase $N$ by a multiple and lift the unit residues.
At inert and ramified primes the exponents are fixed by $J$.

For $p\ge13$ the evaluation vanishes separately for every exponent
$a$. Indeed, if more than one level occurs, some extreme fixes
more than $e/2$ digits in one coordinate. Take this to be $x$,
interchanging the two coordinates if necessary. Freeze all variables
except the last prescribed digit of $x$ at this extreme. Lower
levels in $x$ do not see that digit. Each phase contributes at most
one of its two oriented symbols at the extreme. If a preceding digit
of $x$ is fixed, it selects at most one of the four units, because
their images at an odd split prime are distinct. Thus the extreme
contribution is constant on at least $p-1$ choices and supported on
at most ten. It vanishes separately. We may remove it and repeat,
also within any previously separated levels.

When there is no preceding digit, $e=1$. The external residue
condition again selects at most one unit unless the remaining
denominator ideal divides $(2)$, since two different units have
difference dividing $2$ and the prescribed residue is invertible.
In the exceptional case the remaining norm is $1,2$ or $4$, so
there are no other split primes. The remaining ideal is fixed under
conjugation and its unit group is the image of $\mu_4$. Fixing its
residue leaves a relation $F(x)+F'(y)=0$ on the two first digits.
Here $F'$ is obtained from $F$ by conjugation followed by a fixed
unit to restore the chosen external residue. Thus $F'$ is a
permutation of $F$, forcing both to vanish. This completes the
separation, including the exceptional case.

\subsection{The prime five and the missing lifts}
Fix the exponents at the other primes after the preceding separations.
If $5\nmid J$, all remaining symbols at each fixed ideal have disjoint
supports and there is no relation. Otherwise put $\pi=2+\ii$,
$5^e\Vert J$, and choose generators
\[
 \delta=\delta_0\pi^a\bar\pi^{e-a},\qquad 0\le a\le e,
\]
where $\delta_0$ is prime to $5$. Fix an external invertible residue
$c\bmod\delta_0$ up to units, choosing a block in which some formal
coefficient is nonzero. Evaluate at that representative $c$ and
normalize each numerator in the block to be $c$ externally. Its
remaining freedom is
\[
 H=\{\epsilon\in\mu_4:\epsilon c\equiv c\bmod\delta_0\}.
\]
The remaining symbols are exactly the rectangle orbits of
Section~\ref{sec:rect}. The group $H$ acts freely on both first digits.

If the external ideal and residue orbit differ from their conjugates,
each phase in this block contributes one symbol. Here $H$ is trivial. A nonidentity stabilizer would force $\delta_0\mid2$, in which case
there is only one external unit orbit and it is invariant. Otherwise
both orientations of each phase occur. Choose a unit $\eta$ with
$\eta\bar c\equiv c\bmod\delta_0$. The induced reflection on the
two local coordinates is
\[
 \sigma(x,y)=(\eta\bar y,\eta\bar x).
\]
Any unit needed to change the conjugate generator to the chosen
generator is absorbed in the normalization of the numerator.
In particular $\sigma^2=1$ and $\sigma h\sigma=h^{-1}$ for $h\in H$.
The same involution works at all levels. In either case the passage
from the contributing phase classes to formal terms is injective,
with a doubled symbol at a fixed point in the paired case.

Lemma~\ref{lem:rect} yields a parent $P$ of depth $(u,v)$,
$u+v=e-1$. Combining its prefixes with the external residue gives
a unit residue $a_*$ modulo $\delta_*=\delta_0\pi^u\bar\pi^v$.
Set $\beta=a_*/\delta_*$. The lifts of $a_*$ modulo $\pi\delta_*$
are precisely the numerators of the five solutions of
$\pi\alpha=\beta$. If $u>0$ all five are units at $\pi$. If $u=0$,
one lift is divisible by $\pi$ and its reduced denominator norm is
$J/5$. The other four have norm $J$ for their denominator.
The same argument with $v$ applies to $\bar\pi$.

Consequently $D(P)$, with its reflection in the paired case, is
exactly the formal contribution to this block of \eqref{eq:short}
at denominator norm $J$. Here the children fix the extra digit of
the lifted numerator. The other orientation either lies in the
conjugate block or is counted by $\sigma$. This formal contribution
is nonzero, so $\beta$ cannot be a mirror point by
Proposition~\ref{prop:mirror}. All ten classes of the covering
are therefore distinct. At least eight occur at the largest norm,
each represented in the chosen block. Formal injectivity now identifies
their coefficients in the original relation up to one common factor.

Subtract this multiple of \eqref{eq:short}. The support of the
difference has size at most $10+10-2\cdot8=4$. Lemma~\ref{lem:four}
makes the difference zero. This proves Theorem~\ref{thm:short}
for rational phases.

\section{Passing from real phases to rational phases}\label{sec:irr}
We now use equalities of individual spectral values. The main point
is that a relation involving a phase with an irrational coordinate
contains a subrelation that persists under simultaneous rational
specialization. In this section use real vector representatives of
phases and write $\langle\ ,\ \rangle$ for the Euclidean inner product.
For a vector $u$ let $u^\perp=(-u_2,u_1)$.

\begin{proposition}[Rational specialization]\label{prop:specialize}
Suppose $\sum_{j=1}^s c_j H_{\alpha_j}=0$ and fix an index $i$
with $\alpha_i\notin\Q^2$. Let
\[
 \mathcal Q_j=\{Q\in O(2,\Q):Q\alpha_i-\alpha_j\in\Q^2\},
 \qquad I=\{j:\mathcal Q_j\ne\varnothing\}.
\]
Let $V$ be the rational span in $\R$ of $1$, all the coordinates of
the $\alpha_j$ and all the numbers $|\alpha_j|^2$. For every
$\Q$-linear map $f:V\to\Q$ with $f(1)=1$, applied coordinatewise,
\begin{equation}\label{eq:spec}
 \sum_{j\in I}c_j H_{f(\alpha_j)}=0 .
\end{equation}
In particular $i\in I$ and the phases in this identity can approach
the corresponding original phases simultaneously.
\end{proposition}

\begin{proof}
Choose a rational linear functional $\ell:V\to\Q$ annihilating $1$
such that $u_j=\ell(\alpha_j)\ne0$ whenever $\alpha_j\notin\Q^2$.
Each forbidden condition is a proper subspace of the dual of
$V/\Q$, and a finite union of proper subspaces cannot exhaust it.
After scaling we have $u_j\in\Z^2$. Put $u=u_i\ne0$.
For $Q\in\mathcal Q_j$ we have $Qu=u_j$, so there are at most
two such maps. The set $\mathcal Q_i$ is a subgroup. All nonempty
$\mathcal Q_j$ have the same cardinality $m$, since composition gives
$\mathcal Q_j=Q_0\mathcal Q_i$ for any $Q_0\in\mathcal Q_j$.

For $j\in I$, $Q\in\mathcal Q_j$ define the rational lattice coset
\[
 C_{j,Q}=Q^{-1}(\alpha_j+\Z^2)-\alpha_i\subset\Q^2 .
\]
All these cosets are periodic under a common lattice $M\Z^2$, by
clearing the denominators of the finitely many matrices $Q$. We prove
the pointwise identity
\begin{equation}\label{eq:periodic}
 \sum_{j\in I} c_j\sum_{Q\in\mathcal Q_j}
             \ind_{C_{j,Q}}(x)=0\qquad(x\in\Q^2).
\end{equation}

\smallskip\noindent\emph{Equal lengths along a line.}
It suffices to consider $x$ in the union of the cosets. For such
an $x$, $|\alpha_i+x|^2$ occurs in at least one spectrum. Every
occurrence of this length in the $j$th spectrum is a solution
$w\in\Z^2$ of
\begin{equation}\label{eq:equal-length}
 |\alpha_j+w|^2=|\alpha_i+x|^2 .
\end{equation}
Applying $\ell$ to the expanded equality, using that both $w$ and
$x$ are rational vectors, gives
\[
 \langle u_j,w\rangle=r+\delta_j,\qquad
 r=\langle u,x\rangle,\qquad
 \delta_j=\tfrac12\ell(|\alpha_i|^2-|\alpha_j|^2).
\]
If $u_j=0$ this permits only $r=-\delta_j$. Otherwise write
\[
 a_j=\langle u_j,\alpha_j\rangle,\quad
 b_j=\langle u_j^\perp,\alpha_j\rangle,\quad
 \lambda_j=|u_j|/|u|,\quad T=\langle u^\perp,x\rangle .
\]
Resolving the squared norms in the two perpendicular directions gives
\begin{align}
 (\langle u_j^\perp,w\rangle+b_j)^2
   &=\lambda_j^2(T+b_i)^2+K_j(r),\label{eq:transverse}\\
 K_j(r)&=\lambda_j^2(r+a_i)^2-(r+\delta_j+a_j)^2 .\nonumber
\end{align}

Translate $x$ by an integer multiple of $Mu$. This preserves every
membership in \eqref{eq:periodic}. We may thus avoid all exceptional
$r$ for rational targets and all real roots of the finitely many
nonzero polynomials $K_j$. Keep this new $r$ fixed and translate
further by $nMu^\perp$, $n=1,2,\ldots$. Now $T$ runs through an
arithmetic progression of positive integral step $D=M|u|^2$.

If $K_j$ is not identically zero, \eqref{eq:transverse} requires an
integer of the form
\begin{equation}\label{eq:close}
 \langle u_j^\perp,w\rangle=
      \pm\lambda_j(T+b_i)-b_j+O(1/T).
\end{equation}
For rational $\lambda_j$ the main term has finitely many residues
modulo $1$. For large $T$ an integer solution would force the main
term itself to be that integer, contradicting $K_j(r)\ne0$.
For irrational $\lambda_j$ the possible indices $n$ have upper
density zero. Indeed, for each sign and fixed positive integer $B$,
the distance to the nearest integer of $dD\lambda_j$ has a positive
minimum over $1\le d\le B$. Two solutions of that sign within $B$
steps would violate this bound for sufficiently large $n$ by
\eqref{eq:close}. Letting $B$ grow proves the density assertion.
There are finitely many targets, so we can take a single large
translate avoiding all of these coincidences, with $T+b_i\ne0$.

\smallskip\noindent\emph{Counting the remaining occurrences.}
For a remaining solution $K_j$ vanishes identically, which forces
$\lambda_j=1$ and $a_i=\delta_j+a_j$. The projections in
\eqref{eq:equal-length} agree longitudinally and agree up to sign
transversely. Hence
\[
 \alpha_j+w=Q(\alpha_i+x),\qquad
 Qu=u_j,\qquad Qu^\perp=\pm u_j^\perp .
\]
The two orthogonal maps so defined have rational entries, as the
two bases consist of integral vectors of matching lengths.
Moreover $Q\alpha_i-\alpha_j=w-Qx$ is rational, so
$Q\in\mathcal Q_j$ and $x\in C_{j,Q}$. Conversely every such membership
gives a solution. The two signs cannot give the same $w$, since
$T+b_i\ne0$. Thus the inner sum in \eqref{eq:periodic} counts exactly
the spectral multiplicity at this translate. The assumed heat trace
relation makes their weighted sum zero. Periodicity transports that
identity to the original $x$.

\smallskip\noindent\emph{Specializing the phases.}
For $Q\in\mathcal Q_j$ the vector $Q^{-1}\alpha_j-\alpha_i$ is
rational and is fixed by $f$. Therefore the same coset satisfies
\[
 C_{j,Q}=Q^{-1}\big(f(\alpha_j)+\Z^2\big)-f(\alpha_i).
\]
Multiply \eqref{eq:periodic} by $\exp(-t|x+f(\alpha_i)|^2)$ and
sum over the union of the cosets. Each individual coset sum is
absolutely convergent and equals $H_{f(\alpha_j)}(t)$. Each $j\in I$
occurs exactly $m$ times, so division by $m$ gives \eqref{eq:spec}.
Only the original matrices are counted, even if specialization
introduces extra symmetries. Finally choose a rational basis of $V$
starting with $1$ and approximate every other basis element by
rationals. Extending linearly gives a sequence of maps $f$ tending
pointwise to the inclusion of $V$ in $\R$.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:short}]
If any phase has an irrational coordinate, apply
Proposition~\ref{prop:specialize} to it. Distinct classes remain
distinct under sufficiently close approximation, since the symmetry
group on the torus is finite. The rational case applied to
\eqref{eq:spec} gives $|I|=10$, so $I$ contains every index of the
original relation. Pass to a subsequence with fixed ordering of the
two sets of five and fixed square symmetries on the ten phases. The
corresponding base points have a convergent subsequence in $X$.
The equations defining the two fibers pass to the limit. Each
limiting fiber still contains five distinct classes, and the two
sets are disjoint by the original distinctness. The limiting base
point is off the mirrors by Proposition~\ref{prop:mirror}. The
coefficients in \eqref{eq:spec} are unchanged, so the original
relation has the form \eqref{eq:short}. The converse follows from
\eqref{eq:fiber} and Proposition~\ref{prop:mirror}.
\end{proof}

\subsection*{Independent finite checks of the support bound}
The following computations use only the covering identities
\eqref{eq:fiber} and the original spectral multiplicities. We include
them to distinguish the dimension of the space of relations from
the number of its shortest directions. Each direction is counted up
to a common nonzero scalar.
\begin{center}
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$N$ & Classes & Rank & Nullity & Support ten & Subsets tested\\
\midrule
25  & 91   & 90   & 1   & 1   & 0\\
65  & 561  & 546  & 15  & 15  & 0\\
125 & 2016 & 1950 & 66  & 66  & 0\\
130 & 2211 & 2142 & 69  & 66  & 48\\
169 & 3655 & 3640 & 15  & 0   & 0\\
250 & 8001 & 7725 & 276 & 276 & 2487\\
\bottomrule
\end{tabular}
\end{center}
The script \texttt{check\_short.py} enumerates pairs of conjugate
fibers at split primes dividing $N$ and retains a set of relation
vectors independent modulo $1\,000\,003$. Independently it reduces
physical shell rows, including the zero shell, over the same field.
On each grid the two ranks add to the number of classes. The nonzero
minors give lower bounds over $\C$, so the retained relation vectors
form a basis over $\C$.

For a combination of basis vectors with nonzero coefficients, every
coordinate occurring in exactly one selected vector survives. First
count only coordinates unique in the entire basis. If their total
exceeds ten, the subset can be discarded. The last column counts all
remaining subsets of size at least two. Recounting coordinates unique
within each such subset gives a minimum of $18$ at $N=130$ and $16$
at $N=250$. Thus on these six grids only single basis vectors can
attain support at most ten. Each one that does has five entries $+1$
and five entries $-1$ from a norm-five pair. None of these finite
checks is used in the proof of Theorem~\ref{thm:short}.

\section*{Author contributions, AI assistance and review}
Rui Hao directed the research on recovering phases from spectra on the square torus and on the role of Gaussian integers in classifying isospectral sums.

OpenAI's ChatGPT and Codex assisted with the mathematical arguments, checks, organization and preparation of the English manuscript. AI tools generated most of the English text.

Rui Hao has reviewed and understood parts of this work, including the main results, without independently checking every proof. He has authorized public posting of this version. The internal checks do not constitute external peer review.

\smallskip
\noindent\textit{Rights notice.} No permission is granted to use this manuscript for training or fine-tuning AI models without the rights holder's express written consent.

\end{document}